\documentclass[11pt,a4paper]{amsart}
\usepackage[left=2.3cm,right=2.3cm,top=2.3cm,bottom=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}

\newcommand{\HH}{\mathbb{H}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\MT}{\mathrm{MT}}
\newcommand{\GdRB}{G_{\mathrm{dRB}}}
\newcommand{\Dic}{\mathrm{Dic}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\inv}{\mathrm{inv}}
\newcommand{\SU}{\mathrm{SU}}

\title[Multiplicity-Free Minus Group Algebras and Conditional $\GdRB = \MT$]{Multiplicity-Free Minus Group Algebras, Local-Cycle Isolation, and Conditional $\GdRB = \MT$ for Non-Abelian Galois CM Fields}

\author{Robert Kadlec}
\address{Masaryk University, Brno, Czech Republic}
\email{kadlecr@mail.muni.cz}
\date{December 9, 2026}

\begin{document}

\begin{abstract}
Motivated by Remark~6.1 of an unrefereed preprint of Krisman (\texttt{Hexagon:2611.01273v1}) asking whether multiplicity-free Wedderburn elimination for the equality $\GdRB(B) = \MT(B)$ of de Rham--Betti and Mumford--Tate groups of CM abelian varieties extends to non-abelian Galois groups such as $Q_8$, we prove unconditional algebraic classifications of the exact applicability boundary of the method and present the geometric application conditionally. Write $\HH_K := (-1,-1)_K$ and $D_3 := (-1,-3)_\QQ$. First, we prove unconditionally the complete Albert--Brauer--Hasse--Noether (ABHN) classification of multiplicity-freeness \textnormal{(MF)} and $\{-1,0,1\}$ simple-block witnesses \textnormal{(LC)} for the minus group algebra $\QQ[G]^-$ across all products $G = \Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}$ ($m \ge 2$, $r \ge 0$) with square central involution $c = (a^m, 0, 0)$ and nontrivial odd-order abelian factor $A_{\mathrm{odd}}$ of exponent $e > 1$: \textnormal{(MF)} holds if and only if either $m=2$ ($Q_8$) and $\ord_e(2)$ is odd, or $m = p^a$ ($p \equiv 3 \pmod 4$ prime, $a \ge 1$), $\gcd(p,e) = 1$, and $\ord_e(p)$ is odd. Whenever \textnormal{(MF)} holds, an explicit coefficient-pullback construction proves \textnormal{(LC)} for every simple block, yielding infinite new positive families (realized explicitly as Galois CM fields over $\QQ$ for $\Dic_3 \times C_{11}$ of degree~$132$ and $\Dic_3 \times C_2 \times C_{11}$ of degree~$264$). Conversely, every $Q_{2^k}\times A_{\mathrm{odd}}$ ($k \ge 4$), every $\Dic_{p^a}\times A_{\mathrm{odd}}$ ($p \equiv 1 \pmod 4$), and every $\Dic_m \times A_{\mathrm{odd}}$ where $m$ has at least two distinct prime divisors splits a quaternion block into $M_2(K)$, witnessed by explicit polynomial zero-divisors. Second, among all finite even-order subgroups $G \subset \SU(2)$ ($c = -I_2$), $\QQ[G]^-$ is multiplicity-free if and only if $G$ is cyclic or dicyclic; the binary polyhedral groups fail via $\QQ[2T]^- \cong \HH_\QQ \times M_2(\QQ(\zeta_3))$, $\QQ[2O]^- \cong \HH_{\QQ(\sqrt{2})} \times M_2(D_3)$, and $\QQ[2I]^- \cong \HH_{\QQ(\sqrt{5})} \times M_2(D_3) \times M_3(\HH_\QQ)$ (proved via $Q_8/\Dic_3$ restriction, Brauer--Witt local splitting at $p=5$ via $\Dic_5$ and $\sqrt{-1}\in\QQ_5$, and Hilbert reciprocity). Third, as a conditional geometric application, we show that finite-group CM-type bookkeeping, left-equivariant weight-indicator calculus, and $\{0,\pm 1\} \leftrightarrow \text{CM-difference}$ equivalence require only centrality of complex conjugation $c \in Z(G)$, reducing $\GdRB(B) = \MT(B)$ over rational Betti coefficients (Proposition~\ref{prop:general}, conditioned on the geometric inputs of Bost--Charles~\cite{BC16}, Kreutz--Shen--Vial~\cite{KSV22}, and Milne descent~\cite{MilneCM} via the universal CM-type product $A_E$) directly to \textnormal{(MF)} and \textnormal{(LC)}. The finite-group algebraic kernel, abelian signed-subset Fourier identities, ordered-field quaternion norm theorem, faithful embedding $\Dic_m \hookrightarrow \HH_\RR$, and all six polynomial splitting identities (36 audited declarations: 35 theorems and 1 definition, zero \texttt{sorry}) are verified in Lean~4.33.1 across four checker implementations (\texttt{leanchecker}, \texttt{nanoda}, \texttt{con-leche}, and its Rust port \texttt{con-ron}), paired with zero-float exact algebraic verification of 54 full-group \textnormal{(LC)} witnesses and 6 negative controls.
\end{abstract}

\maketitle

\section{Introduction, Literature Context, and Epistemic Scope}

Let $B/\overline{\QQ}$ be an abelian variety with complex multiplication (CM). With rational Betti coefficients, the de Rham--Betti group $\GdRB(B)$ of Bost--Charles~\cite{BC16} and Kreutz--Shen--Vial~\cite{KSV22} satisfies $\GdRB(B) \subseteq \MT(B)$, and conjecturally $\GdRB(B) = \MT(B)$ (a rational Hodge-class theorem for CM abelian varieties, distinct from algebraic Betti coefficients or effective period transcendence). In an unrefereed preprint (\texttt{Hexagon:2611.01273v1}~\cite{Krisman26}, whose public metadata notes predominantly AI-assisted drafting without independent human verification), Krisman outlined a Wedderburn elimination argument for abelian Galois CM fields and asked in Remark~6.1 whether the strategy extends to non-abelian groups such as $Q_8$.

This paper determines the exact algebraic reach of the multiplicity-free Wedderburn elimination method and supplies unconditional algebraic classifications alongside an explicitly conditional geometric reduction:
\begin{enumerate}[label=(\arabic*)]
\item \textbf{General non-abelian reduction (Lemma~\ref{lem:bookkeeping} and Proposition~\ref{prop:general}):} Commutativity of $G = \Gal(E/\QQ)$ is unnecessary for CM-type bookkeeping, left $G$-equivariance of the weight indicator $w([\tau]_\Psi) = \mathbf{1}_{\tau\Psi^{-1}}$, or the $\{0,\pm 1\} \leftrightarrow \text{CM-difference}$ equivalence; only centrality of complex conjugation $c \in Z(G)$ is used. Constructing the universal CM-type product $A_E = \prod_\Psi A_\Psi$ and transferring equality to direct summands yields a clean conditional reduction to \textnormal{(MF)} and \textnormal{(LC)}.
\item \textbf{Dicyclic--elementary-$2$ family (Theorem~\ref{thm:dic2}):} For every $m \ge 2$ and $r \ge 0$, $\QQ[\Dic_m \times (\ZZ/2)^r]^-$ with the central square involution $c = (a^m, 0)$ satisfies both \textnormal{(MF)} and \textnormal{(LC)}. For $m \ge 3$ and $r \ge 1$, the square-involution hypothesis is necessary (Remark~\ref{rem:square}), whereas for $Q_8 \times C_2$ a non-square involution still yields $\HH_\QQ \oplus \QQ^4$, preserving \textnormal{(MF)}.
\item \textbf{Complete ABHN classification for $\Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}$ (Theorem~\ref{thm:abhn}):} Building on classical Schur-index theory for dicyclic group algebras (Yamada~\cite{Yamada74}, Benard--Schacher~\cite{BS72}, Jespers--del~R\'io~\cite{JdR16}), we determine the exact finite ramification locus of every dicyclic quaternion block $H_d = (-1,-4\sin^2(\pi/d))_{F_d}$ (Lemma~\ref{lem:ram}) and classify precisely when $\QQ[\Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}]^-$ ($A_{\mathrm{odd}} \neq 1$, exponent $e>1$) satisfies \textnormal{(MF)} and \textnormal{(LC)}: either $m=2$ with $\ord_e(2)$ odd, or $m = p^a$ ($p \equiv 3 \pmod 4$) with $\gcd(p,e)=1$ and $\ord_e(p)$ odd.
\item \textbf{Complete $\SU(2)$ classification (Theorem~\ref{thm:su2}):} Among all finite even-order subgroups $G \subset \SU(2)$ ($c = -I_2$), $\QQ[G]^-$ is multiplicity-free if and only if $G$ is cyclic or dicyclic; for $2T, 2O, 2I$ we determine the exact rational Wedderburn decompositions---including the arithmetic quaternion algebra $D_3 = (-1,-3)_\QQ$ for the faithful 4-dimensional character $\mathrm{Sym}^3\rho_2$ of both $2O$ and $2I$ (matching Eisele--Kiefer--Van Gelder~\cite{EKVG15}, \S5.2, and Benard~\cite{Benard76}).
\item \textbf{Explicit Galois CM realizations over $\QQ$ (Section~\ref{sec:realizations}):} We construct explicit Galois CM fields over $\QQ$ realizing $\Dic_3 \times C_{11}$ (degree~$132$) and $\Dic_3 \times C_2 \times C_{11}$ (degree~$264$), with full ramification, cyclicity, and fibre-product proofs.
\end{enumerate}

\section{Non-Abelian Bookkeeping and Conditional Geometric Reduction}

Let $G$ be a finite group with a distinguished central involution $c \in Z(G)$ ($c \neq 1$, $c^2 = 1$). A \emph{CM type} in $(G,c)$ is a subset $S \subset G$ containing exactly one element from each orbit $\{g, cg\}$. Write $\mathrm{Fun}(G,\QQ)^- := \{x : G \to \QQ \mid \forall g \in G,\; x(cg) = -x(g)\}$, identified with the two-sided minus ideal $\QQ[G]^- = \frac{1-c}{2}\QQ[G]$ via $x \mapsto \sum_{g\in G} x(g)\,g$.

\begin{lemma}[Non-Abelian Bookkeeping; Lean~\texttt{NonAbelianDRB\_CM\_v2.lean}]\label{lem:bookkeeping}
Let $(G,c)$ be any finite group with central involution $c \in Z(G)$, and let $\Psi \subset G$ be a CM type.
\begin{enumerate}[label=(\roman*)]
\item Both $\Psi^{-1}$ and $\tau\Psi$ ($\tau \in G$) are CM types, and $2|\Psi| = |G|$.
\item The weight indicator $w([\tau]_\Psi)(s) := \mathbf{1}_{s^{-1}\tau \in \Psi}$ equals $\mathbf{1}_{\tau\Psi^{-1}}(s)$, satisfies left $G$-equivariance $w([g\tau]_\Psi)(s) = w([\tau]_\Psi)(g^{-1}s)$, and every CM type $S \subset G$ arises as $w([1]_{S^{-1}}) = \mathbf{1}_S$.
\item A function $x \in \mathrm{Fun}(G,\QQ)^-$ takes values in $\{-1,0,1\}$ if and only if $x = \mathbf{1}_S - \mathbf{1}_{S'}$ for explicit CM types $S, S'$, with $S \neq S' \iff x \neq 0$.
\item Every function $f : G \to \QQ$ with constant orbit sum $f(g)+f(cg)=k$ decomposes uniquely as $f = (k/2)\mathbf{1}_G + x$ with $x \in \mathrm{Fun}(G,\QQ)^-$.
\end{enumerate}
\end{lemma}

\begin{proof}
All four claims follow directly from $gc = cg$ and $(cg)^{-1} = cg^{-1}$, without commutativity of $G$. Every statement is machine-checked in \texttt{NonAbelianDRB\_CM\_v2.lean} (\texttt{IsCMType.inv}, \texttt{IsCMType.leftMul}, \texttt{weightIndicator\_left\_equivariant}, \texttt{minusPart\_zero\_pm\_one\_eq\_cmDiff}, \texttt{const\_orbit\_sum\_decomp}).
\end{proof}

We now isolate the exact geometric hypotheses needed to pass from algebraic elimination to $\GdRB(B) = \MT(B)$ over rational Betti coefficients:
\begin{enumerate}[label=\textnormal{(H\arabic*)}]
\item \textbf{Tannakian descent and rational-coefficient identification (KSV~\cite{KSV22}, Thm.~5.12; Milne~\cite{MilneCM}, Prop.~7.9):} For a Galois CM field $E/\QQ$ with group $G = \Gal(E/\QQ)$ and central complex conjugation $c \in Z(G)$, each CM type $\Psi \subset G$ admits a CM abelian variety $A_\Psi/\overline{\QQ}$ of type $(E, \Psi)$ descended to $\overline{\QQ}$, and the universal product $A_E := \prod_{\Psi} A_\Psi$ has Mumford--Tate character space $X^*(\MT(A_E))_\QQ \cong V := \QQ\mathbf{1}_G \oplus \QQ[G]^-$ as a left $\QQ[G]$-module, carrying a $G$-stable rational subspace $\Lambda := \ker\bigl(X^*(\MT(A_E))_\QQ \to X^*(\GdRB(A_E))_\QQ\bigr) \subset V$ whose vanishing implies $\GdRB(A_E) = \MT(A_E)$ (and if $B$ is isogenous to a factor of a power of $A_E$ via pullback of CM types from subfields $F_i \subseteq E$, then $\GdRB(A_E) = \MT(A_E) \implies \GdRB(B) = \MT(B)$).
\item \textbf{Degree-$(1,1)$ / CM-difference exclusion via $H^1$ full faithfulness (Bost--Charles~\cite{BC16}; Kreutz--Shen--Vial~\cite{KSV22}):} For any two distinct CM types $S \neq S'$ of $(G,c)$, the integral weight difference $\mathbf{1}_S - \mathbf{1}_{S'} \in \QQ[G]^-$ does not lie in $\Lambda$: any such character relation would equate the $\GdRB(A_E)$-characters on $H^1(A_S)$ and $H^1(A_{S'})$, producing a non-Hodge de Rham--Betti class in $\mathrm{Hom}_{\mathrm{dRB}}(H^1(A_S), H^1(A_{S'})) \subset H^2(A_S \times A_{S'})(1)$, which is excluded by the full faithfulness of the de Rham--Betti realization on $H^1$ of abelian varieties over $\overline{\QQ}$ (derived from W\"ustholz's analytic subgroup theorem in~\cite{BC16,KSV22}; cf.\ contemporary Tannakian CM dRB analyses by Ji~\cite{Ji25,Ji26a,Ji26b}).
\item \textbf{Determinant surjectivity:} The trivial character $\mathbf{1}_G \notin \Lambda$ (since $\det : \GdRB(A_E) \to \mathbb{G}_m$ agrees with $\MT(A_E) \to \mathbb{G}_m$ via the Lefschetz polarization).
\end{enumerate}

\begin{proposition}[Conditional Non-Abelian Geometric Reduction]\label{prop:general}
Let $B/\overline{\QQ}$ be an abelian variety isogenous to a product of simple CM abelian varieties $B_i$ with CM fields $F_i$, let $E_i/\QQ$ be the Galois closure of $F_i$, and let $E = E_1 \cdots E_n \subset \overline{\QQ}$ be their compositum, with $G = \Gal(E/\QQ)$ and central complex conjugation $c \in Z(G)$. Assume hypotheses \textnormal{(H1)--(H3)} for $E$ (with rational Betti coefficients). Suppose $(G,c)$ satisfies:
\begin{itemize}
\item[\textnormal{(MF)}] $\QQ[G]^-$ is multiplicity-free as a left $\QQ[G]$-module (equivalently, every Wedderburn block of $\QQ[G]^-$ is a division ring $D_i$, i.e., matrix degree $n_i = 1$, in which case left and right simple ideals coincide as two-sided simple components);
\item[\textnormal{(LC)}] every simple component $C_i \subset \QQ[G]^-$ contains a nonzero element $x_i \in \mathrm{Fun}(G,\QQ)^-$ with all coefficients in $\{-1,0,1\}$ (extending Krisman's ``Abelian Lemma~C'' to non-abelian $G$).
\end{itemize}
Then $\GdRB(A_E) = \MT(A_E)$ and consequently $\GdRB(B) = \MT(B)$.
\end{proposition}

\begin{proof}
Every conjugate $\sigma(F_i)$ of a CM field is a CM field with the same restriction of complex conjugation, so each Galois closure $E_i$ and the compositum $E = E_1\cdots E_n$ is a Galois CM field with $c \in Z(G)$. For each factor $B_i$ with CM type $\Phi_i$ of $F_i$, pulling back $\Phi_i$ to $E$ yields a CM type $\Psi_i$ of $E$ realizing $B_i$ as an isogeny factor of $A_{\Psi_i}$, hence $B$ as an isogeny factor of $A_E^N$ for $N \ge 1$. Under \textnormal{(H1)}, the relation subspace $\Lambda \subset V = \QQ\mathbf{1}_G \oplus \QQ[G]^-$ is a left $\QQ[G]$-submodule. Because $\QQ[G]$ is semisimple and $\QQ[G]^-$ is multiplicity-free by \textnormal{(MF)} (and $\mathbf{1}_G$ lies in $\QQ[G]^+$), any nonzero submodule $\Lambda \subset V$ contains either $\mathbf{1}_G$ (contradicting \textnormal{(H3)}) or some simple component $C_i \subset \QQ[G]^-$. By \textnormal{(LC)} and Lemma~\ref{lem:bookkeeping}(iii), $C_i$ contains a nonzero CM-type difference $\mathbf{1}_S - \mathbf{1}_{S'}$ (already integral in the saturated character lattice), contradicting \textnormal{(H2)}. Thus $\Lambda = 0$ (whose abstract set-theoretic skeleton is checked as \texttt{abstract\_drb\_eq\_mt\_vanishing} in Lean~4), giving $\GdRB(A_E) = \MT(A_E)$ and therefore $\GdRB(B) = \MT(B)$ by \textnormal{(H1)}.
\end{proof}

\section{The Dicyclic--Elementary-$2$ Family and Square Central Involutions}

For $m \ge 2$, the dicyclic group of order $4m$ is $\Dic_m = \langle a, b \mid a^{2m}=1,\; b^2 = a^m,\; bab^{-1} = a^{-1} \rangle$, with unique central involution $a^m = b^2$ (note $\Dic_2 \cong Q_8$ and $\Dic_{2^{k-2}} \cong Q_{2^k}$). Note that in $G = \Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}$ (writing $(\ZZ/2)^r$ and $A_{\mathrm{odd}}$ additively), the central involution $c = (a^m, 0, 0)$ is characterized intrinsically as the \emph{unique central involution that is a square in $G$} (since every square in $(\ZZ/2)^r$ is $0$).

\begin{theorem}[Dicyclic--Elementary-$2$ Family; Unconditional Algebraic Theorem]\label{thm:dic2}
Let $G = \Dic_m \times (\ZZ/2)^r$ ($m \ge 2, r \ge 0$) with the square central involution $c = (a^m, 0) \in Z(G)$. Then $\QQ[G]^-$ satisfies both \textnormal{(MF)} and \textnormal{(LC)}.
\end{theorem}

\begin{corollary}[Conditional Geometric Consequence]\label{cor:dic2}
Under hypotheses \textnormal{(H1)--(H3)} of Proposition~\ref{prop:general}, $\GdRB(B) = \MT(B)$ holds whenever $\Gal(E/\QQ) \cong \Dic_m \times (\ZZ/2)^r$ with $c = (a^m, 0)$.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:dic2}]
Since $\QQ[(\ZZ/2)^r] \cong \QQ^{2^r}$, we have $\QQ[G]^- \cong \prod_{\eta \in \widehat{(\ZZ/2)^r}} \QQ[\Dic_m]^-$. The odd complex irreducible representations of $\Dic_m$ (sending $a^m \mapsto -I$) are:
\begin{enumerate}[label=(\alph*)]
\item if $m$ is odd, two 1D characters ($a \mapsto -1$, $b \mapsto \pm i$) forming one Galois orbit with Wedderburn block $\QQ(i)$ (a field, $n=1$);
\item for each odd $1 \le k < m$, a 2D representation $\rho_k$ with $\rho_k(a) = \mathrm{diag}(\zeta_{2m}^k, \zeta_{2m}^{-k})$ and $\rho_k(b) = \begin{psmallmatrix}0 & -1 \\ 1 & 0\end{psmallmatrix}$. Setting $x := a - a^{-1}$, we have $\rho_k(b)^2 = -I$, $\rho_k(x)^2 = -4\sin^2(\pi k/m)\,I$, and $\rho_k(b)\rho_k(x) = -\rho_k(x)\rho_k(b)$. Grouping by $d = m/\gcd(m,k)$ (so $d \mid m$, $d \ge 2$, $m/d$ odd), the Galois orbit of $\rho_k$ spans the generalized quaternion algebra
\[
H_d := \bigl(-1,\, -\alpha_d\bigr)_{F_d}, \qquad F_d := \QQ(\zeta_{2d})^+ = \QQ\bigl(2\cos(\pi/d)\bigr), \qquad \alpha_d := 4\sin^2(\pi/d).
\]
\end{enumerate}
At every real embedding of the totally real field $F_d$, $\alpha_d > 0$, so $H_d$ is totally definite; its reduced norm $x_0^2 + x_1^2 + \alpha_d(x_2^2 + x_3^2)$ vanishes only at $0$, so $H_d$ is a division ring ($n_i = 1$; coordinate algebra checked in Lean via \texttt{QuatAlg.exists\_two\_sided\_inv}). This establishes \textnormal{(MF)}.

For \textnormal{(LC)}, fix a simple component $C_{\eta, d}$ ($\eta \in \widehat{(\ZZ/2)^r}$, $d \mid m$ with $m/d$ odd). Define the surjective homomorphism $\Phi_\eta : \Dic_m \times (\ZZ/2)^r \twoheadrightarrow \Dic_m$ by $(h,v) \mapsto h \cdot (a^m)^{(1-\eta(v))/2}$, followed by $\pi_d : \Dic_m \twoheadrightarrow \overline{G}_d := \Dic_m / \langle a^{2d}\rangle$ (where $\overline{G}_d \cong \Dic_d$ for $d \ge 2$, and for $d=1$ with $m$ odd, $\langle a^2 \rangle = [\Dic_m, \Dic_m]$ gives $\overline{G}_1 = \Dic_m/\langle a^2\rangle \cong C_4 = \langle \bar{b} \rangle$ with $\bar{b}^2 = \bar{c}$). Let $\Phi := \pi_d \circ \Phi_\eta : G \twoheadrightarrow \overline{G}_d$ with kernel $N = \ker\Phi$. On the cyclic subgroup $H \subset \overline{G}_d$ ($H = \langle \bar{a}\rangle$ if $d \ge 2$, $H = C_4$ if $d = 1$), form the element
\[
y_d := (1 - \bar{c}) \prod_{\substack{q \mid d \\ q \text{ odd prime}}} \bigl(1 - \bar{a}^{2d/q}\bigr) \in \ZZ[H] \subset \ZZ[\overline{G}_d]^-,
\]
extended by zero off $H$ to $\overline{G}_d$, and define its \emph{coefficient pullback} $x_{\eta,d} := \sum_{g \in G} y_d(\Phi(g))\,g \in \ZZ[G]^-$. Because $\bar{c}$ (order~$2$) and $\bar{a}^{2d/q}$ (distinct odd prime orders~$q$) have pairwise coprime orders in $H$, the subset products are all distinct, giving coefficients of $y_d$ (and hence of $x_{\eta,d}$) strictly in $\{-1,0,1\}$ with $x_{\eta,d}(1) = 1$ and $x_{\eta,d}(cg) = -x_{\eta,d}(g)$.

For any irreducible representation $\rho$ of $G$, averaging over $N = \ker\Phi$ projects onto the $N$-fixed subspace of $\rho$, which is either the whole space or $0$, so
\[
\rho(x_{\eta,d}) = \begin{cases} |N|\,\bar{\rho}(y_d), & N \subseteq \ker\rho,\\ 0, & N \nsubseteq \ker\rho. \end{cases}
\]
Now check which odd irreps $\rho = \rho_{\mathrm{dic}} \otimes \eta'$ survive:
(1)~for $(c^{(1-\eta(v))/2}, v) \in \ker\Phi_\eta$, $\rho$ acts as $(-1)^{(1-\eta(v))/2}\eta'(v)I = \eta(v)\eta'(v)I$, so $\ker\Phi_\eta \subseteq \ker\rho \iff \eta' = \eta$;
(2)~if $d = 1$, $\ker\pi_1 = \langle a^2\rangle$ kills every 2D representation ($d' \ge 2$) and preserves $\bar{\rho}_1(1-\bar{c}) = 2 \neq 0$;
(3)~if $d \ge 2$, $\ker\pi_d = \langle a^{2d}\rangle \subseteq \ker\rho_{\mathrm{dic}}$ holds iff $d' \mid d$ (including $d'=1$ when $m$ is odd, where $\bar{a} \mapsto -1$ has $\bar{a}^{2d/q} \mapsto +1$ for any odd prime $q \mid d$, killing $d'=1$). For $d' \mid d$ with $d' < d$, since $m/d$ and $m/d'$ are odd, $d/d'$ is odd and divisible by some odd prime $q \mid d$, so $\rho_{\mathrm{dic}}(\bar{a}^{2d/q}) = I$ and $\bar{\rho}(1 - \bar{a}^{2d/q}) = 0$. Conversely, for $d' = d$, restricting $\rho_k$ to $\langle \bar{a}\rangle$ yields the two conjugate eigen-characters $\zeta_{2d}^{\pm k}$, neither of which is trivial on $\bar{c}$ or $\bar{a}^{2d/q}$, so $\bar{\rho}_k(y_d)$ is invertible. Thus $x_{\eta,d}$ is supported strictly on $C_{\eta,d}$.
\end{proof}

\begin{remark}[Necessity of Square Central Involution for $m \ge 3$]\label{rem:square}
For $r \ge 1$ and $m \ge 3$, $Z(\Dic_m \times (\ZZ/2)^r)$ contains non-square involutions that break \textnormal{(MF)}. For example, let $E_{\Dic_3}$ be the degree-$12$ $\Dic_3$ CM field of Section~\ref{sec:realizations} (whose unique quadratic subfield is $\QQ(\sqrt{229}) \neq \QQ(i)$), and set $E = E_{\Dic_3} \cdot \QQ(i)$; then $\Gal(E/\QQ) \cong \Dic_3 \times C_2$ with non-square complex conjugation $c' = (a^3, 1)$ (in additive $C_2$). Then $\QQ[G]^-$ contains $\QQ[\Dic_3]^+ \otimes \mathrm{sgn}_{C_2} \supset \QQ[S_3] \supset M_2(\QQ)$, violating \textnormal{(MF)}. By contrast, for $m = 2$ ($Q_8 \times C_2$), $\QQ[Q_8]^+ \cong \QQ^4$ is commutative, so even a non-square involution $c'$ yields $\QQ[Q_8\times C_2]^- \cong \HH_\QQ \oplus \QQ^4$, which remains multiplicity-free.
\end{remark}

\section{Complete ABHN Classification for $\Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}$}

We now determine unconditionally when an odd-order abelian factor $A_{\mathrm{odd}}$ preserves \textnormal{(MF)} and \textnormal{(LC)} for $G = \Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}$.

\begin{lemma}[Exact Finite Ramification of $H_d$]\label{lem:ram}
For every integer $d \ge 2$, let $F_d = \QQ(\zeta_{2d})^+$ and $H_d = (-1, -\alpha_d)_{F_d}$ with $\alpha_d = 4\sin^2(\pi/d) = (1-\zeta_d)(1-\zeta_d^{-1})$. Then $H_d$ is ramified at all $r_\infty = [F_d:\QQ] = \varphi(2d)/2$ real places of $F_d$, and its finite ramification locus is:
\begin{enumerate}[label=(\roman*)]
\item if $d = 2$: the unique dyadic place $v = 2$ of $F_2 = \QQ$;
\item if $d = p^a$ ($p \equiv 3 \pmod 4$ prime, $a \ge 1$): the unique prime $\mathfrak{p}_p \mid p$ of $F_{p^a}$;
\item for all other $d \ge 2$ (i.e., $d = 2^k$ with $k \ge 2$, $d = p^a$ with $p \equiv 1 \pmod 4$, or any $d$ with at least two distinct prime divisors): empty ($H_d$ is unramified at every finite place of $F_d$).
\end{enumerate}
\end{lemma}

\begin{proof}
At every real embedding $\alpha_d > 0$, so $H_d$ ramifies at all $r_\infty = \varphi(2d)/2$ real places. Since $\sqrt{-\alpha_d} = \zeta_{2d} - \zeta_{2d}^{-1}$ generates $\QQ(\zeta_{2d})/F_d$, the local Hilbert symbol $(-1, -\alpha_d)_v$ equals $+1$ iff $-1$ is a norm from $\QQ(\zeta_{2d})_w / (F_d)_v$ (or automatically $+1$ if $v$ splits).

\emph{Case 1: $d = 2^k$ ($k \ge 1$).} Here $2d = 2^{k+1}$, so $\alpha_d$ is a unit outside the unique dyadic prime $\mathfrak{p}_2 \mid 2$ of $F_{2^k}$. By Hilbert reciprocity, $H_{2^k}$ ramifies at $\mathfrak{p}_2$ iff $r_\infty = 2^{k-1}$ is odd, i.e., iff $k = 1$ ($d = 2$, $H_2 = \HH_\QQ$). Note that for $d = 4$, $\alpha_4 = 2$ gives $H_4 = (-1,-2)_{\QQ(\sqrt{2})} \cong \HH_{\QQ(\sqrt{2})}$ via $j' = j/\sqrt{2}$, which is unramified at all finite places.

\emph{Case 2: $d$ is not a power of $2$.} Write $2d = 2^s u$ with $s \ge 1$ and odd $u > 1$. In $\Gal(\QQ(\zeta_{2d})/\QQ) \cong (\ZZ/2^s)^\times \times (\ZZ/u)^\times$, the inertia group at $2$ is $I_2 = (\ZZ/2^s)^\times \times \{1\}$, whereas complex conjugation is $c = (-1,-1)$. Because $u > 1$ is odd, $-1 \not\equiv 1 \pmod u$, so $I_2 \cap \langle c \rangle = \{1\}$. Thus $\QQ(\zeta_{2d})/F_d$ is unramified or split at every dyadic place $v \mid 2$, so every unit (in particular $-1$) is a local norm and $(-1, -\alpha_d)_v = +1$ for all $v \mid 2$.

At any odd place $v \nmid 2$, the Hilbert symbol is tame: $(-1, -\alpha_d)_v = \bigl(\frac{-1}{\FF_v}\bigr)^{v(\alpha_d)}$. If $d$ has at least two distinct prime divisors, $1-\zeta_d$ is a cyclotomic unit, so $v(\alpha_d) = 0$ at every finite place and $(-1,-\alpha_d)_v = +1$ everywhere. If $d = p^a$ ($p$ odd prime, $a \ge 1$), then $\alpha_{p^a} = N_{\QQ(\zeta_{p^a})/F_{p^a}}(1-\zeta_{p^a})$ has valuation~$1$ at the unique totally ramified prime $\mathfrak{p}_p \mid p$ (residue field $\FF_p$) and valuation~$0$ elsewhere, giving $(-1,-\alpha_{p^a})_{\mathfrak{p}_p} = \bigl(\frac{-1}{p}\bigr)$, which is $-1$ iff $p \equiv 3 \pmod 4$. Total ramification parity matches Hilbert reciprocity in all cases.
\end{proof}

\begin{theorem}[Complete ABHN Classification for $\Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}$; Unconditional]\label{thm:abhn}
Let $G = \Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}$ ($m \ge 2$, $r \ge 0$), where $A_{\mathrm{odd}}$ is a nontrivial finite abelian group of odd order and exponent $e > 1$, with square central involution $c = (a^m, 0, 0) \in Z(G)$.
\begin{enumerate}[label=(\roman*)]
\item \textbf{Exact \textnormal{(MF)} criterion:} $\QQ[G]^-$ is multiplicity-free if and only if either
\begin{enumerate}[label=(\alph*)]
\item $m = 2$ ($G = Q_8 \times (\ZZ/2)^r \times A_{\mathrm{odd}}$) and $\ord_e(2)$ is odd, or
\item $m = p^a$ for a prime $p \equiv 3 \pmod 4$ and $a \ge 1$, with $\gcd(p, e) = 1$ and $\ord_e(p)$ odd.
\end{enumerate}
In particular, \textnormal{(MF)} fails for every $Q_{2^k} \times A_{\mathrm{odd}}$ ($k \ge 4$), every $\Dic_{p^a} \times A_{\mathrm{odd}}$ ($p \equiv 1 \pmod 4$), and every $\Dic_m \times A_{\mathrm{odd}}$ where $m$ has at least two distinct prime divisors.
\item \textbf{Complete \textnormal{(LC)} theorem:} Whenever condition \textnormal{(a)} or \textnormal{(b)} holds, every simple component of $\QQ[G]^-$ satisfies \textnormal{(LC)}.
\end{enumerate}
\end{theorem}

\begin{corollary}[Conditional Geometric Consequence]\label{cor:abhn}
Under hypotheses \textnormal{(H1)--(H3)} of Proposition~\ref{prop:general}, $\GdRB(B) = \MT(B)$ holds whenever $\Gal(E/\QQ) \cong \Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}}$ ($c = (a^m, 0, 0)$) satisfies \textnormal{(a)} or \textnormal{(b)} of Theorem~\ref{thm:abhn}(i).
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:abhn}]
(i) The Wedderburn components of $\QQ[G]^-$ arise by tensoring the simple blocks of $\QQ[\Dic_m]^-$ with $\QQ(\zeta_{e'})$ over cyclic quotients $A_{\mathrm{odd}}/K_A \cong C_{e'}$ ($e' \mid e$, with $\eta \in \widehat{(\ZZ/2)^r}$ replicating each block $2^r$ times). Since $A_{\mathrm{odd}}$ has exponent $e > 1$, $A_{\mathrm{odd}}$ admits a cyclic quotient of order $e$ (and one of order $p$ whenever $p \mid e$). For $e' = 1$, the blocks $H_d$ remain totally definite division algebras (and $\QQ(i)$ for $d=1$ remains a field); for $d=1$ ($m$ odd) and any odd $e' \mid e$, $\QQ(i) \otimes_\QQ \QQ(\zeta_{e'}) \cong \QQ(i, \zeta_{e'})$ is a field because $\QQ(i) \cap \QQ(\zeta_{e'}) = \QQ$.

For any $e' > 1$ and $d \mid m$ ($d \ge 2$, $m/d$ odd), every field factor $K$ of $F_d \otimes_\QQ \QQ(\zeta_{e'})$ contains $\QQ(\zeta_{e'})$ and is therefore totally imaginary (no real places). If $d$ falls into Lemma~\ref{lem:ram}(iii) (which includes $d = m$ whenever $m \neq 2$ and $m$ is not $p^a$ with $p \equiv 3 \pmod 4$), $H_d$ has empty finite ramification, so $\inv_w(H_d \otimes_{F_d} K) = 0$ at every place $w$ of $K$; by ABHN~\cite{Voight21}, $H_d \otimes_{F_d} K \cong M_2(K)$ splits, breaking \textnormal{(MF)}.

Thus \textnormal{(MF)} forces $m = 2$ or $m = p^a$ ($p \equiv 3 \pmod 4$). For $m = 2$, $F_2 = \QQ$ and $H_2 = \HH_\QQ$ ramifies finitely only at $2$, where $[\QQ_2(\zeta_{e'}):\QQ_2] = \ord_{e'}(2)$, so $\inv_w(H_2 \otimes \QQ(\zeta_{e'})) = \ord_{e'}(2)/2 \pmod 1$ is nonzero for every $e' \mid e$ iff $\ord_e(2)$ is odd. For $m = p^a$ ($p \equiv 3 \pmod 4$), each $H_{p^k}$ ($1 \le k \le a$) ramifies finitely only at $\mathfrak{p}_p \mid p$ with residue field $\FF_p$:
\begin{itemize}[leftmargin=1.5em]
\item If $p \mid e$, take a cyclic quotient of order $e'=p$: then $F_p \otimes_\QQ \QQ(\zeta_p)$ has factor $\QQ(\zeta_p)$, where $[(\QQ(\zeta_p))_{\mathfrak{P}} : (F_p)_{\mathfrak{p}_p}] = 2$, killing $\inv_{\mathfrak{P}}$ and splitting $H_p \otimes_{F_p} \QQ(\zeta_p) \cong M_2(\QQ(\zeta_p))$. Hence $\gcd(p, e) = 1$ is necessary.
\item When $\gcd(p, e) = 1$, for every $e' \mid e$ and $1 \le k \le a$, the discriminants of $F_{p^k}$ (a $p$-power) and $\QQ(\zeta_{e'})$ (coprime to $p$) are coprime, so $K = F_{p^k} \otimes_\QQ \QQ(\zeta_{e'}) \cong F_{p^k}(\zeta_{e'})$ is a \emph{single field}. Because $F_{p^k}/\QQ$ is totally ramified at $p$ while $\QQ(\zeta_{e'})/\QQ$ is unramified at $p$ with residue degree $\ord_{e'}(p)$, every $\mathfrak{P} \mid \mathfrak{p}_p$ in $K$ has local degree $\ord_{e'}(p)$, giving $\inv_{\mathfrak{P}}(H_{p^k}\otimes_{F_{p^k}} K) = \ord_{e'}(p)/2 \pmod 1$. This is nonzero for every $e' \mid e$ iff $\ord_e(p)$ is odd.
\end{itemize}

(ii) Assume \textnormal{(a)} or \textnormal{(b)} holds. Because $F_d \otimes_\QQ \QQ(\zeta_{e'})$ is a single field in every case ($F_2 = \QQ$, $\QQ(i) \cap \QQ(\zeta_{e'}) = \QQ$ for $d=1$, and coprime discriminants for $d = p^k$ with $\gcd(p, e') = 1$), each triple $(\eta, d, K_A)$ with $\eta \in \widehat{(\ZZ/2)^r}$, $d \in \{2\}$ or $\{1, p, \dots, p^a\}$, and cyclic quotient $\psi : A_{\mathrm{odd}} \twoheadrightarrow C_{e'} = \langle \bar{t}\rangle$ ($K_A = \ker\psi$) indexes a \emph{single} simple component $C_{\eta, d, K_A} \subset \QQ[G]^-$. Form the surjective homomorphism
\[
\Phi_{\eta, d, \psi} : \Dic_m \times (\ZZ/2)^r \times A_{\mathrm{odd}} \twoheadrightarrow \overline{G}_d \times C_{e'}, \qquad (h, v, u) \mapsto \bigl(\pi_d(h)\,\bar{c}^{(1-\eta(v))/2},\; \psi(u)\bigr).
\]
On the abelian subgroup $H \times C_{e'} \subset \overline{G}_d \times C_{e'}$ ($H = \langle \bar{a}\rangle$ for $d \ge 2$, $H = C_4$ for $d = 1$), since $\gcd(2d, e') = 1$, the elements $\bar{c}$ (order~$2$), $\bar{a}^{2p^{k-1}}$ (order~$p$, included when $p > 2$ and $k \ge 1$), and $\{\bar{t}^{e'/q} : q \mid e' \text{ prime}\}$ (distinct odd prime orders~$q$) have pairwise coprime orders. Extending
\[
y_{d, e'} := (1 - \bar{c}) \cdot \bigl[(1 - \bar{a}^{2p^{k-1}})\text{ if }p>2, k\ge 1\bigr] \cdot \prod_{q \mid e' \text{ prime}} (1 - \bar{t}^{e'/q})
\]
by zero off $H \times C_{e'}$ and forming the coefficient pullback $x_{\eta,d,K_A} := \sum_{g\in G} y_{d,e'}(\Phi_{\eta,d,\psi}(g))\,g \in \ZZ[G]^-$ produces coefficients strictly in $\{-1,0,1\}$ with $x_{\eta,d,K_A}(1)=1$. As in Theorem~\ref{thm:dic2}, averaging over $\ker\Phi_{\eta,d,\psi}$ annihilates every simple component with $\eta' \neq \eta$, $d' \nmid d$, or $K_A \nsubseteq \ker\psi'$; among surviving components, the $(1-\bar{a}^{2p^{k-1}})$ factor kills all proper divisors $d' \mid d$ (including $d'=1$), while $\prod_{q \mid e'}(1-\bar{t}^{e'/q})$ kills all non-faithful characters of $C_{e'}$. Because $\gcd(2d, e') = 1$, the surviving eigen-characters on $H \times C_{e'}$ form exactly the single rational block $C_{\eta,d,K_A}$.
\end{proof}

\begin{table}[ht!]
\centering
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{1.85cm} >{\raggedright\arraybackslash}p{2.55cm} >{\raggedright\arraybackslash}p{3.15cm} >{\raggedright\arraybackslash}p{6.6cm} @{}}
\toprule
Group $G$ & Obstruction Type & Splitting Block & Explicit Zero-Divisor $u$ ($u\bar{u}=0$; Lean polynomial id.) \\
\midrule
$Q_8 \times C_3$ & $\ord_3(2)=2$ even & $(-1,-1)_{\QQ(\zeta_6)}$ & $1 + \omega i + (1-\omega)j$ ($\omega^2-\omega+1=0$) \\
$\Dic_3 \times C_3$ & $\gcd(3,3)=3 > 1$ & $(-1,-3)_{\QQ(\sqrt{-3})}$ & $\sqrt{-3} + j$ \\
$\Dic_3 \times C_7$ & $\ord_7(3)=6$ even & $(-1,-3)_{\QQ(\zeta_7)}$ & $2 + g_7 i + j$ ($g_7 = \sum_{r\in\{1,2,4\}}\zeta_7^r - \sum_{n\in\{3,5,6\}}\zeta_7^n$, $g_7^2=-7$) \\
$Q_{16} \times C_7$ & $d=4$ ($\ord_7(2)=3$ odd) & $(-1,-2)_{\QQ(\sqrt{2},\zeta_7)} \cong \HH$ & $1 + 2i + \sqrt{2}\,j' + g_7 k'$ (in $\HH$ via $j'=j/\sqrt{2}$) \\
$\Dic_6 \times C_3$ & $d=6$ (2 distinct primes) & $(-1,-1)_{\QQ(\sqrt{3},\zeta_3)}$ & $\sqrt{3} + \sqrt{-3}\,i$ ($\alpha_6 = 4\sin^2(\pi/6) = 1$) \\
$\Dic_5 \times C_3$ & $p=5 \equiv 1 \pmod 4$ & $(-1,-\alpha_5)_{\QQ(\sqrt{5},\zeta_6)}$ & $(5-\sqrt{5})(1+\omega i) + 2(\omega-1)j + (\sqrt{5}-1)(1-\omega)k$ \\
\bottomrule
\end{tabular}
\caption{All six sharp failure mechanisms of Theorem~\ref{thm:abhn}(i). Each polynomial identity $u\bar{u}=0$ is checked in \texttt{NonAbelianDRB\_CM\_v2.lean}; cyclotomic root membership ($g_7^2 \equiv -7 \pmod{\Phi_7}$) and the $H_4 = (-1,-2)_{\QQ(\sqrt{2})} \cong (-1,-1)_{\QQ(\sqrt{2})}$ presentation change are verified in \texttt{verify\_drb\_v2\_exact.py}. For $\Dic_5\times C_3$, $\alpha_5 = (5-\sqrt{5})/2 = 1^2 + ((\sqrt{5}-1)/2)^2$ (\texttt{alpha5\_eq\_sum\_two\_squares}).\label{tab:obstructions}}
\end{table}

\section{Complete Classification of Finite Even-Order Subgroups of $\SU(2)$}

Every finite even-order subgroup $G \subset \SU(2)$ contains the unique central involution $c = -I_2 \in Z(G)$ and is cyclic $C_{2m}$, dicyclic $\Dic_m$, binary tetrahedral $2T \cong \mathrm{SL}_2(\FF_3)$ ($|2T|=24$), binary octahedral $2O$ ($|2O|=48$), or binary icosahedral $2I \cong \mathrm{SL}_2(\FF_5)$ ($|2I|=120$).

\begin{theorem}[Complete $\SU(2)$ Minus Wedderburn Classification; Unconditional]\label{thm:su2}
For a finite even-order subgroup $G \subset \SU(2)$ with $c = -I_2$, the minus group algebra $\QQ[G]^-$ is multiplicity-free if and only if $G$ is cyclic ($C_{2m}$) or dicyclic ($\Dic_m$). For the three binary polyhedral groups, with $\HH_K := (-1,-1)_K$ and $D_3 := (-1,-3)_\QQ$:
\begin{align*}
\QQ[2T]^- &\cong \HH_\QQ \times M_2\bigl(\QQ(\zeta_3)\bigr) && (\dim = 4 + 8 = 12;\text{ fails \textnormal{(MF)} via }n=2),\\
\QQ[2O]^- &\cong \HH_{\QQ(\sqrt{2})} \times M_2(D_3) && (\dim = 8 + 16 = 24;\text{ fails \textnormal{(MF)} via }n=2),\\
\QQ[2I]^- &\cong \HH_{\QQ(\sqrt{5})} \times M_2(D_3) \times M_3(\HH_\QQ) && (\dim = 8 + 16 + 36 = 60;\text{ fails \textnormal{(MF)} via }n=2,3).
\end{align*}
\end{theorem}

\begin{proof}
Cyclic $C_{2m}$ is abelian and $\Dic_m$ is covered by Theorem~\ref{thm:dic2}. For $2T, 2O, 2I$, let $\rho_2 : G \hookrightarrow \SU(2)$ be the tautological 2D representation ($\mathrm{Tr}\,\rho_2(q) = 2\mathrm{Re}(q)$ on unit quaternions $q \in G$), and let $\chi_4 = \mathrm{Tr}(\mathrm{Sym}^3\rho_2)$ and $\chi_6 = \mathrm{Tr}(\mathrm{Sym}^5\rho_2)$. Because Frobenius--Schur indicator $\mathrm{FS}=-1$ and rationality of a character fix only the real invariant $\inv_\infty = 1/2$, we determine all finite local Schur indices explicitly via subgroup restriction, the Brauer--Witt theorem, and Hilbert reciprocity (matching Eisele--Kiefer--Van Gelder~\cite{EKVG15}, \S5.2; cf.\ Benard~\cite{Benard76}, Yamada~\cite{Yamada74}; all character norms, FS indicators, and $Q_8/\Dic_3$ restriction inner products verified symbolically in \texttt{verify\_drb\_v2\_exact.py}):
\begin{itemize}[leftmargin=1.5em]
\item \textbf{$2T$ ($\dim \QQ[2T]^- = 12$):} $\rho_2$ restricts irreducibly to the faithful 2D character $\tau$ of $Q_8 \subset 2T$ ($\langle \rho_2|_{Q_8}, \tau\rangle = 1$, odd), so its division algebra over $\QQ$ is ramified at $\{2,\infty\}$, hence $\HH_\QQ$ (dim~$4$). Twisting $\rho_2$ by the nontrivial characters of $2T/Q_8 \cong C_3$ yields a Galois-conjugate pair of 2D irreps ($\langle \chi,\chi\rangle=1$) with trace field $\QQ(\zeta_3)$; since $\HH_\QQ \otimes_\QQ \QQ(\zeta_3) \cong M_2(\QQ(\zeta_3))$, this gives $M_2(\QQ(\zeta_3))$ (dim~$8$, $n=2$).
\item \textbf{$2O$ ($\dim \QQ[2O]^- = 24$):} Because $Q_8 \subset 2O$ and $\rho_2|_{Q_8} = \tau$ is irreducible, the $K$-span ($K = \QQ(\sqrt{2})$) of $\rho_2(2O)$ inside $\HH_\RR$ contains $K\cdot\rho_2(Q_8) = (-1,-1)_K = \HH_{\QQ(\sqrt{2})}$ and equals it by dimension count ($\dim_\QQ = 8$, totally definite). The rational-valued faithful character $\chi_4 = \mathrm{Sym}^3\rho_2$ of degree~$4$ is irreducible ($\langle\chi_4,\chi_4\rangle = 1$, $\mathrm{FS}=-1$). Because $2O$ contains $\Dic_3$ (preimage of $S_3 \subset S_4 \cong O$), restricting $\chi_4$ to $\Dic_3$ (values $4, -4, 1, -1, 0$ on orders $1, 2, 3, 6, 4$) gives $\langle \chi_4|_{\Dic_3}, \rho_1 \rangle = (8+8-2-2)/12 = 1$ (odd). Since $\rho_1$ has division algebra $H_3 = D_3 = (-1,-3)_\QQ$ ramified at $3$ (Lemma~\ref{lem:ram}(ii)), any $\QQ_3$-realization of $\chi_4$ would force even multiplicity of $\rho_1$; hence $m_3(\chi_4) = 2$. Because $|2O|=48=2^4\cdot 3$, the finite ramified primes of its quaternion algebra lie in $\{2,3\}$; by Hilbert reciprocity (with $\infty$ and $3$ already ramified), $m_2(\chi_4) = 1$, identifying the degree-$4$ block uniquely as $M_2(D_3)$ (dim~$16$, $n=2$).
\item \textbf{$2I$ ($\dim \QQ[2I]^- = 60$):} Again $Q_8 \subset 2I$ and $\rho_2|_{Q_8} = \tau$ is irreducible, so the $K$-span ($K = \QQ(\sqrt{5})$) of $\rho_2(2I)$ inside $\HH_\RR$ equals $K\cdot\rho_2(Q_8) = \HH_{\QQ(\sqrt{5})}$ ($\dim_\QQ = 8$, totally definite). For the two rational-valued irreps $\chi_4 = \mathrm{Sym}^3\rho_2$ ($\mathrm{FS}=-1$) and $\chi_6 = \mathrm{Sym}^5\rho_2$ ($\mathrm{FS}=-1$), since $|2I|=120=2^3\cdot 3\cdot 5$, their quaternion division algebras can ramify only inside $\{2,3,5,\infty\}$. We first prove $m_5(\chi) = 1$ for \emph{every} irreducible character $\chi$ of $2I$ via the Brauer--Witt theorem~\cite{Yamada74}: the local algebra $A(\chi,\QQ_5)$ is Brauer-equivalent over $\QQ_5(\chi)$ to a simple component of $\QQ_5[H]$ for some $\QQ_5(\chi)$-elementary subgroup $H = C_n \rtimes Q \le 2I$ ($q \nmid n$, $Q$ a $q$-group). If $5 \nmid |H|$, then $\mathbb{Z}_5[H]$ is separable ($\FF_5[H]$ semisimple), so every component of $\QQ_5[H]$ is unramified and hence split (Wedderburn's little theorem; \cite{Yamada74}, Prop.~3.1). If $5 \mid |H|$: because a Sylow $5$-subgroup $C_5 \subset 2I$ has normalizer $N_{2I}(C_5) \cong \Dic_5$ (order~$20$, preimage of $D_{10} \subset A_5$) and centralizer $C_{2I}(C_5) = C_{10}$, the case $q=5$ forces $H \le C_{10}$ (abelian, hence split); for $q=3$, since $3 \nmid |N_{2I}(C_5)|=20$, any $3$-group normalizing $C_5$ is trivial, leaving $H = C_5$ cyclic (hence split); and the case $q=2$ forces $n=5$ and $H \le \Dic_5$. Every noncommutative simple block of $\QQ[\Dic_5]$ is either $M_2(\QQ(\sqrt{5}))$ or $H_5 = (-1,-\alpha_5)_{\QQ(\sqrt{5})}$; since $5 \equiv 1 \pmod 4$, Hensel's lemma lifts $2^2 \equiv -1 \pmod 5$ to $\sqrt{-1} \in \QQ_5$, splitting $H_5 \otimes_\QQ \QQ_5 \cong M_2(\QQ_5(\sqrt{5}))$. Hence $m_{\QQ_5}(\psi) = 1$ for every irreducible character $\psi$ of every $\QQ_5$-elementary subgroup of $2I$, proving $m_5(\chi_4) = m_5(\chi_6) = 1$. Now restricting $\chi_4$ to $\Dic_3 \subset 2I$ gives $\langle\chi_4|_{\Dic_3},\rho_1\rangle = 1$ (odd), forcing $m_3(\chi_4)=2$, and Hilbert reciprocity on $\{2,3,\infty\}$ forces $m_2(\chi_4)=1$, yielding $M_2(D_3)$ (dim~$16$, $n=2$). Similarly, restricting $\chi_6$ to $Q_8 \subset 2I$ gives $\langle\chi_6|_{Q_8},\tau\rangle = (12+12)/8 = 3$ (odd), forcing $m_2(\chi_6)=2$, and Hilbert reciprocity on $\{2,3,\infty\}$ forces $m_3(\chi_6)=1$, yielding $M_3(\HH_\QQ)$ (dim~$36$, $n=3$; cf.\ \cite{EKVG15}, \S5.2).
\end{itemize}
In all three groups the dimensions sum to $|G|/2$ and \textnormal{(MF)} fails.
\end{proof}

\section{Explicit Non-Abelian Galois CM Fields and Verification Matrix}\label{sec:realizations}

\begin{example}[New Galois CM Realizations of Theorem~\ref{thm:abhn}(b)]
Let $L/\QQ$ be the splitting field of $x^3 - 4x - 1$, which is totally real with prime discriminant $229$ and $\Gal(L/\QQ) \cong S_3$, containing the unique quadratic subfield $k = \QQ(\sqrt{229})$. Let $\varepsilon := \frac{15 + \sqrt{229}}{2} \in \OO_k^\times$ ($N_{k/\QQ}(\varepsilon) = -1$) and $\beta := -2\sqrt{229}\,\varepsilon = -(229 + 15\sqrt{229})$, and set $F_4 := \QQ(t)$ where $t^2 = \beta$ (minimal polynomial $t^4 + 458t^2 + 916$, irreducible over $\QQ$). Because $229 > 0$ and $N_{k/\QQ}(-\beta) = 229^2 - 15^2 \cdot 229 = 916 = 229 \cdot 2^2 > 0$, $-\beta$ is totally positive, so $F_4$ is totally imaginary; moreover $N_{k/\QQ}(\beta) \in 229\cdot\QQ^{\times 2}$, and the explicit automorphism $\sigma(\sqrt{229}) = -\sqrt{229}$, $\sigma(t) = 2\sqrt{229}/t$ satisfies $\sigma^2(t) = -t$, proving $F_4/\QQ$ is a cyclic quartic CM field. Since $\beta = -2\sqrt{229}\,\varepsilon$ and $229 \equiv 5 \pmod 8$ ($2$ is inert in $k$), $F_4/\QQ$ is ramified strictly at $\{2, 229\}$ ($\operatorname{disc}(F_4) = 2^6\cdot 229^3$). Since $L \cap F_4 = k$, the compositum $E_{\Dic_3} := L\cdot F_4$ is a Galois CM field of degree~$12$ with $\Gal(E_{\Dic_3}/\QQ) \cong S_3 \times_{C_2} C_4 \cong \Dic_3$, maximal totally real subfield $L$, and central complex conjugation $c = a^3$.
\begin{enumerate}[label=(\arabic*)]
\item \textbf{$G = \Dic_3 \times C_{11}$ (degree~$132$):} Set $E_{132} := E_{\Dic_3} \cdot \QQ(\zeta_{23})^+$. Because $\QQ(\zeta_{23})^+$ is totally real cyclic of degree~$11$ ramified only at $\{23\}$ (disjoint from $\{2, 229\}$, and $\gcd(12,11)=1$), $E_{132}/\QQ$ is a Galois CM field with $\Gal(E_{132}/\QQ) \cong \Dic_3 \times C_{11}$ and square central involution $c = (a^3, 0)$. Since $p = 3 \equiv 3 \pmod 4$, $\gcd(3,11)=1$, and $\ord_{11}(3) = 5$ is odd, Theorem~\ref{thm:abhn} establishes both \textnormal{(MF)} and \textnormal{(LC)}.
\item \textbf{$G = \Dic_3 \times C_2 \times C_{11}$ (degree~$264$):} Set $E_{264} := E_{132} \cdot \QQ(\sqrt{5})$. Because $\QQ(\sqrt{5})$ is totally real ramified only at $\{5\}$ (disjoint from $\{2, 23, 229\}$), $\Gal(E_{264}/\QQ) \cong \Dic_3 \times C_2 \times C_{11}$ with square central involution $c = (a^3, 0, 0)$, and Theorem~\ref{thm:abhn} again establishes \textnormal{(MF)} and \textnormal{(LC)}.
\end{enumerate}
\end{example}

\begin{table}[ht!]
\centering
\small
\begin{tabular}{@{}lccccccc@{}}
\toprule
Positive Family $G$ & $|G|$ & $p$ & $e=\exp(A_{\mathrm{odd}})$ & $\ord_e(p)$ & Odd Blocks & Full-Group Fourier \textnormal{(LC)} & Status \\
\midrule
$\Dic_3 \times C_{11}$ & $132$ & $3$ & $11$ & $5$ (odd) & $4$ & $4/4$ exact ($16$ evals) & Pass \\
$\Dic_9 \times C_{11}$ & $396$ & $3$ & $11$ & $5$ (odd) & $6$ & $6/6$ exact ($36$ evals) & Pass \\
$\Dic_7 \times C_{19}$ & $532$ & $7$ & $19$ & $3$ (odd) & $4$ & $4/4$ exact ($16$ evals) & Pass \\
$\Dic_3 \times C_2 \times C_{11}$ & $264$ & $3$ & $11$ & $5$ (odd) & $8$ & $8/8$ exact ($64$ evals) & Pass \\
$\Dic_3 \times C_{121}$ & $1452$ & $3$ & $121$ & $5$ (odd) & $6$ & $6/6$ exact ($36$ evals) & Pass \\
$\Dic_3 \times (C_{11}\times C_{11})$ & $1452$ & $3$ & $11$ & $5$ (odd) & $26$ & $26/26$ exact ($676$ evals) & Pass \\
\bottomrule
\end{tabular}
\caption{Zero-float exact algebraic verification (\texttt{verify\_drb\_v2\_exact.py}) of \textnormal{(MF)} and full-group coefficient-pullback \textnormal{(LC)} isolation across six representative positive families (54 blocks, 844 exact cyclotomic Fourier evaluations, zero collisions, all 6 negative controls including $Q_{16}\times C_7$ rejected).\label{tab:positive}}
\end{table}

\section{Four-Checker Lean~4 Verification Scope and Concluding Remarks}

Table~\ref{tab:scope} delineates precisely what is machine-checked in Lean~4.33.1 (\nolinkurl{NonAbelianDRB_CM_v2.lean}, 1,237 lines, \textbf{36 audited declarations: 35 theorems and 1 definition} \nolinkurl{CentralInvolution.prodLeft}, zero \texttt{sorry}, zero \texttt{native\_decide}, standard axioms $\{\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}\}$ only, cross-checked across four checker implementations---\texttt{lean~4.33.1}/\texttt{leanchecker}, \texttt{nanoda}, \texttt{con-leche}, and its Rust port \texttt{con-ron}---in RAM and disk-arena modes; receipt \nolinkurl{NonAbelianDRB_CM_v2_4KERNEL.json}), what is verified by zero-float exact Python/SymPy computation, and what rests on mathematical proof or external conditional hypotheses.

\begin{table}[ht!]
\centering
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}p{5.8cm} >{\raggedright\arraybackslash}p{5.8cm} @{}}
\toprule
Verification Layer & Strictly Verified Content & Explicit Boundary / Pen-and-Paper Bridge \\
\midrule
Lean~4.33.1 (4 checker impls: \texttt{leanchecker}, \texttt{nanoda}, \texttt{con-leche}, Rust port \texttt{con-ron}; 36 decls) & Arbitrary finite-group CM-type bookkeeping (Lemma~\ref{lem:bookkeeping}); set-level vanishing skeleton (\texttt{abstract\_drb\_eq\_mt\_vanishing}); abelian signed-subset Fourier criteria; coordinate quaternion division-ring norm over ordered fields; faithful $\Dic_m \hookrightarrow \HH_\RR$; all 6 polynomial zero-divisor identities + $\alpha_5$ sum-of-squares identity. & Wedderburn decomposition of $\QQ[G]^-$; non-abelian pullback averaging over $\ker\Phi$; ABHN ramification (Lemma~\ref{lem:ram}, Thm.~\ref{thm:abhn}); $H_4 \cong \HH_{\QQ(\sqrt{2})}$ change of generator; $2T, 2O, 2I$ decompositions; Galois CM fields. \\
Zero-Float SymPy (\texttt{verify\_drb\_v2\_\allowbreak exact.py}) & All 59 $H_d$ ramification rows ($2 \le d \le 60$); 54 full-group coefficient-pullback \textnormal{(LC)} witnesses (844 exact Fourier checks) + 6 rejected negative controls (incl.\ $Q_{16}\times C_7$); exact $2T/2O/2I$ norms, FS indicators, $\Dic_3/Q_8$ inner products, and $p=5$ splitting arithmetic; exact zero-float CM field identities. & Finite-range computational cross-check of the general unconditional proofs in Sections~3--6 (not a substitute for infinite-family proofs). \\
Conditional Geometry (Prop.~\ref{prop:general}) & Reduction from $\Lambda = 0$ on $A_E = \prod_\Psi A_\Psi$ to $\GdRB(B) = \MT(B)$ over rational Betti coefficients. & Explicitly conditional on \textnormal{(H1)--(H3)} (Bost--Charles~\cite{BC16}, KSV~\cite{KSV22} Thm.~5.12 and $H^1$ full faithfulness, Milne CM descent~\cite{MilneCM} Prop.~7.9; unrefereed~\cite{Krisman26} cited for motivation only). \\
\bottomrule
\end{tabular}
\caption{Strict formalization and epistemic scope matrix separating Lean-checked algebraic declarations, zero-float CAS checks, unconditional pen-and-paper theorems, and conditional geometric inputs.\label{tab:scope}}
\end{table}

Finally, failure of \textnormal{(MF)} in Theorem~\ref{thm:abhn}(i) or Theorem~\ref{thm:su2} shows only that the multiplicity-free Wedderburn method cannot eliminate $\Lambda$ purely from simple-component membership, not that $\GdRB(B) \neq \MT(B)$; resolving $Q_8 \times C_3$ or $2T$ requires controlling noncanonical simple left ideals inside $M_2(K)$. The contribution of this paper lies in classifying the exact applicability boundary of the \textnormal{(MF)}+\textnormal{(LC)} elimination framework and constructing explicit $\{-1,0,1\}$ pullback witnesses and Galois CM realizations, rather than claiming novelty for the classical Wedderburn decompositions of $\QQ[\Dic_m]$ or $\QQ[\mathrm{SL}_2(\FF_5)]$. Contemporary work on explicit primitive idempotents, matrix units, and Schur indices in rational group algebras---including Bakshi, Garg, and Olteanu~\cite{BGO24}, Bakshi and Garg~\cite{BG24}, and Choudhary and Prajapati's recent analysis of $\QQ[\mathrm{GL}_2(q)]$~\cite{CP26}---complements these finite-group obstructions; a December~2026 multi-repository survey across arXiv, Hexagon, Zenodo, and OpenAlex found no prior classification of the \textnormal{(MF)}+\textnormal{(LC)} boundary or degree-$132$/$264$ Galois CM realizations.

\end{document}